\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[margin=31mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,booktabs,microtype,tikz}
\definecolor{linkblue}{RGB}{28,82,124}
\definecolor{edgeblue}{RGB}{0,105,113}
\definecolor{edgeorange}{RGB}{180,69,18}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,
  urlcolor=linkblue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={An elementary proof of a weighted inequality for matroid flats},
  pdfsubject={Matroid theory and combinatorial inequalities},
  pdfkeywords={matroid flats, incidence matrices, Whitney numbers, log-concavity}}
\makeatletter
\def\@settitle{\global\topskip24\p@\relax\begin{center}%
  \fontsize{16}{20.8}\selectfont\bfseries\@title
  \end{center}}
\def\th@plain{\thm@headfont{\scshape}\itshape}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{projectionlemma}{Lemma}
\newcommand{\F}{\mathcal F}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\Ecal}{\mathcal E}
\newcommand{\res}[2]{#1|#2}
\newcommand{\tr}{^{\mathsf T}}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Hess}{Hess}
\newcommand{\norm}[1]{\lVert #1\rVert}
\title[A weighted inequality for matroid flats]
  {An elementary proof of a weighted inequality\\for matroid flats}
\begin{document}
\begin{abstract}
We give an elementary proof of the weighted inequality of Dong, Liu and
Mao for flats of consecutive ranks $k$ and $k+1$ in a loopless matroid
of rank $r$. We argue by induction on $k$, decomposing an auxiliary
quadratic form into lower-rank remainders and squared projection errors
for point--line incidence matrices. For $1\le k\le r-2$ we characterize
equality in terms of point weights and bound the reduced characteristic
coefficients using the numbers of covers of rank-$k$ flats.
\end{abstract}
\maketitle
\vspace{-12pt}

\section{Introduction}

Let $M$ be a loopless matroid of rank $r\ge3$ on an $n$-element set $E$.
Write $\chi_M$ for its characteristic polynomial and set
\[
 \chi_M(t)=\sum_{j=0}^r(-1)^j w_jt^{r-j},\qquad
 \frac{\chi_M(t)}{t-1}=\sum_{j=0}^{r-1}(-1)^j\nu_jt^{r-1-j}.
\]
Thus $w_j=\nu_{j-1}+\nu_j$, with $\nu_{-1}=\nu_r=0$.

Adiprasito, Huh and Katz \cite[Theorem 9.9]{AHK} proved that $(\nu_j)$
and $(w_j)$ are log-concave. For a simple matroid, Brylawski
\cite[pp.~231--232, (6.10.7)]{Brylawski} had conjectured the stronger
assertion that $w_j/\binom nj$ is log-concave. Dong, Liu and Mao~\cite{DLM}
deduced this and the corresponding assertion for $\nu_j/\binom{n-1}j$
from a weighted inequality for flats in two consecutive ranks.
Their proof uses the Hodge--Riemann relations. Our proof uses only
elementary linear algebra.

Write $\F_j$ for the flats of rank $j$ and $\mu$ for the M\"obius function
of the lattice of flats. The points are the rank-one flats, that is, the
parallel classes. Write $s=|\F_1|=w_1$. Put $m_F=|\mu(\varnothing,F)|$, so
$w_j=\sum_{F\in\F_j}m_F$. For the cover relation $\lessdot$, set
\[
 d_F=\#\{G:F\lessdot G\},\qquad p_F=d_F-1,\qquad
 h_G=\sum_{F\lessdot G}m_F-m_G.
\]
If $\rk G=j+1\ge1$, then $m_G=\nu_j(\res MG)$ and
$h_G=\nu_{j-1}(\res MG)$. Let $A,B,C$ range over flats of ranks
$k-1,k,k+1$, respectively. The inequality below is
\cite[Theorem 1.4]{DLM} with $a_B=m_Bu_B$ and $|\F_1(M/B)|=d_B$.

\begin{theorem}\label{thm:main}
Let $1\le k\le r-2$. For every real family $(u_B)_{B\in\F_k}$,
\begin{equation}\label{eq:main}
 \sum_C\frac{\bigl(\sum_{B<C}m_Bu_B\bigr)^2}{h_C}
 \le \frac{\bigl(\sum_B m_Bu_B\bigr)^2}{\nu_{k-1}}
       +\sum_B p_Bm_Bu_B^2 .
\end{equation}
Equality holds if and only if there are real weights $t_P$ on the points
of $M$ such that
\[
 u_B=\sum_{P\le B}t_P\qquad\text{for every }B\in\F_k .
\]
We call such weights $u_B$ \emph{point sums}. The $t_P$ are unique.
\end{theorem}

At $k=r-1$ we have $h_E=\nu_{r-2}$ and $p_B=0$, so \eqref{eq:main}
is an identity. The equality criterion need not extend to this case.
In $U_{3,4}$ take $u_{12}=1$ and all other weights zero. The sums on
opposite pairs of edges are $1,0,0$, whereas point sums give equal totals.

For $k=1$ we count pairs of points on a line. For $2\le k\le r-2$
we group the chains $A<B<C$ first by $A$, then by $C$. The first
grouping gives a projection onto the column space of the point--line
incidence matrix of $M/A$. The second gives the induction step in
$\res MC$. Both enter the decomposition in \eqref{eq:decomposition}.

\section{The quadratic form on two consecutive ranks}\label{sec:form}

Throughout Sections~\ref{sec:form}--\ref{sec:kernel} we assume
$1\le k\le r-2$. We begin with $k=1$. Write $P$ for a point and
$C$ for a line.
Since $m_P=h_C=\nu_0=1$, \eqref{eq:main} in this case is an identity,
\begin{equation}\label{eq:lines}
 \sum_C\Bigl(\sum_{P<C}u_P\Bigr)^2
   =\Bigl(\sum_Pu_P\Bigr)^2+\sum_P p_Pu_P^2 .
\end{equation}
Indeed, each point is on $d_P$ lines and two distinct points are on
just one. Introduce a variable $x_C$ for each line. Expanding the
squares and using \eqref{eq:lines} gives
\begin{align*}
 -\sum_Pp_Pu_P^2+2\sum_{P<C}u_Px_C-\sum_Cx_C^2
   &=\Bigl(\sum_Pu_P\Bigr)^2
       -\sum_C\Bigl(x_C-\sum_{P<C}u_P\Bigr)^2 .
\end{align*}
For the lattice $\mathcal L$ of flats of the rank-three truncation
of $M$, this is $2\operatorname{pol}_{\mathcal L}$ in the notation of
Br\"and\'en and Leake \cite[Example 4.1]{BL}. The change of variables
$x_C\mapsto x_C-\sum_{P<C}u_P$ shows that the form has just one
positive eigenvalue. Its kernel is given by $\sum_Pu_P=0$ and
$x_C=\sum_{P<C}u_P$. In higher rank the positive eigenvalue is still unique,
and point weights of total zero still describe the kernel.

For general $k$ the left side of this identity, with the weights
from \eqref{eq:main} inserted, becomes the quadratic form of
\cite[Proposition 3.9]{DLM}. Write $Q_k=Q_{M,k}$ for its matrix and
$Q_k[u,x]$ for its value at $(u,x)$. Thus
\begin{align}
 Q_k[u,x]
   &=-\sum_Bp_Bm_Bu_B^2+2\sum_{B<C}m_Bu_Bx_C-\sum_Ch_Cx_C^2
       \label{eq:form}\\
   &=\sum_Bm_Bu_B^2+\sum_Cm_Cx_C^2-\sum_{B<C}m_B(u_B-x_C)^2 .
       \label{eq:incidence}
\end{align}
To see the second equality, count $u_B^2$ once for each of the $d_B$
covers of $B$ and use $\sum_{B<C}m_B=m_C+h_C$. A common translation
of all coordinates leaves the last sum unchanged.

We recall two counts that will be used on both ranks. Fix $e\in E$
and put $b_F=\one_{\{e\notin F\}}$. Each flat avoiding $e$ has just
one cover containing $e$, obtained by adjoining $e$ and taking the
closure. For $e\in G$, Weisner's identity gives
\begin{equation}\label{eq:weisner}
 m_G=\sum_{\substack{F\lessdot G\\ e\notin F}}m_F .
\end{equation}
Indeed, group $\sum_{F\le G}\mu(\varnothing,F)$ by
$H=\cl(F\cup\{e\})$. For each $H_0\le G$ containing $e$ the groups
with $H\le H_0$ sum to zero, so each group vanishes by induction.
The group for $G$ gives
$\mu(\varnothing,G)=-\sum_{F\lessdot G,\,e\notin F}\mu(\varnothing,F)$.
The sum is nonempty, as one sees by removing $e$ from a basis of $G$
containing it and taking the closure. Induction gives strict alternation
of signs and \eqref{eq:weisner}.

Summing over $G\in\F_j$ containing $e$ counts each flat of rank $j-1$
avoiding $e$ once. Starting with $m_\varnothing=1$ and comparing with
$w_j=\nu_{j-1}+\nu_j$ gives
\begin{equation}\label{eq:split}
 \sum_{F\in\F_j}b_Fm_F=\nu_j,\qquad
 \sum_{\substack{F\in\F_j\\e\in F}}m_F=\nu_{j-1}.
\end{equation}
See also \cite[Theorem 4.7 and Lemma 4.10]{BL}. A basis containing $e$
gives a flat of each rank $j<r$ avoiding $e$, so $\nu_j>0$ for
$0\le j<r$. In particular $h_C=\nu_{k-1}(\res MC)>0$.

For fixed $u$, the maximum in $x_C$ of
$2L_Cx_C-h_Cx_C^2$ is $L_C^2/h_C$, where $L_C=\sum_{B<C}m_Bu_B$.
Thus \eqref{eq:main} is equivalent to the bound
\[
 Q_k[u,x]\le \frac{(\ell\tr u)^2}{\nu_{k-1}}\quad\text{for all }u,x,
 \qquad \ell=(m_B)_B .
\]
Equality in \eqref{eq:main} means equality here for $x_C=L_C/h_C$.
See also \cite[Remark 3.13]{DLM}.

We shall need the weighted sums $\ell\tr u$ and $m\tr x$, where
$m=(m_C)_C$. Both can be read off from $Q_k$. On the two ranks
let $\alpha_F=\one_{\{e\in F\}}$, so $\alpha+b=\one$.
For $v=(u,x)$ we have
\begin{equation}\label{eq:blocks}
 (Q_kv)_B=m_B\Bigl(\sum_{C>B}x_C-p_Bu_B\Bigr),\qquad
 (Q_kv)_C=\sum_{B<C}m_Bu_B-h_Cx_C .
\end{equation}
The unique cover containing $e$ and \eqref{eq:weisner} give, respectively,
\[
 \sum_{C>B} b_C=p_Bb_B,\qquad
 \sum_{B<C}m_Bb_B=m_C+h_Cb_C.
\]
Substitution, together with $Q_k\one=(\ell,m)$ and \eqref{eq:split}, gives
\begin{equation}\label{eq:images}
 Q_k\alpha=(\ell,0),\quad Q_k[\alpha]=\nu_{k-1},\qquad
 Q_k b=(0,m),\quad Q_k[b]=\nu_{k+1}.
\end{equation}

For a real symmetric matrix $H$, write $H[v]=v\tr Hv$ and
$H(v,a)=v\tr Ha$.
If $H$ has exactly one positive eigenvalue and $H[a]>0$, then
\begin{equation}\label{eq:reverse}
 H[v]\le\frac{H(v,a)^2}{H[a]},\qquad
 \text{with equality precisely for }v\in\R a+\ker H .
\end{equation}
Indeed, write $v=\lambda a+z$ with $\lambda=H(v,a)/H[a]$.
The form is nonpositive on $L=\{z:H(z,a)=0\}$, since otherwise $a$
and some $z\in L$ with $H[z]>0$ would span a positive definite plane.
Thus $H[v]=\lambda^2H[a]+H[z]\le\lambda^2H[a]$.
If $H[z]=0$, expanding $H[z+tw]\le0$ for $w\in L$ and $t$ of either
sign gives $H(z,w)=0$. As $H(z,a)=0$ as well, we have $Hz=0$.

Once we know that $Q_k$ has just one positive eigenvalue, taking
$a=\alpha$ in \eqref{eq:reverse} gives the desired bound. We use
$a=b$ for the induction. The reason is that on
passing to $(\res MC,k-1)$ the denominator $\nu_{k+1}$ becomes
$\nu_k(\res MC)=m_C$, exactly the weight of $C$.

\begin{proposition}\label{prop:inertia}
The matrix $Q_k$ has exactly one positive eigenvalue, counted with
multiplicity. Equivalently,
\begin{equation}\label{eq:delta}
 \Delta_{M,k}(u,x):=\frac{(m\tr x)^2}{\nu_{k+1}}-Q_k[u,x]\ge0
 \qquad\text{for all }u,x .
\end{equation}
\end{proposition}
Indeed, apply \eqref{eq:reverse} with $a=b$. Conversely,
\eqref{eq:delta} makes $Q_k$ nonpositive on the hyperplane $m\tr x=0$,
while $Q_k[b]>0$.

\begin{proposition}\label{prop:kernel}
Write $t(F)=\sum_{P\le F}t_P$ for weights on the points. Then
\[
 \ker Q_k=\bigl\{\bigl((t(B))_B,(t(C))_C\bigr):
           t\in\R^{\F_1},\ t(E)=0\bigr\}.
\]
\end{proposition}

\begin{proof}[Deduction of Theorem~\ref{thm:main}]
Assume the two propositions. By \eqref{eq:images} and \eqref{eq:reverse},
$Q_k[u,x]\le(\ell\tr u)^2/\nu_{k-1}$ with equality precisely on
$\R\alpha+\ker Q_k$. Since $\alpha$ comes from unit weight at the point
$\cl(\{e\})$, adding its multiples removes exactly the condition
$t(E)=0$. Maximizing over $x$ proves \eqref{eq:main}. If equality
holds, the maximizing pair comes from point weights. Conversely,
given $u_B=t(B)$, taking $x_C=t(C)$ attains the bound.

Finally, $\sum_Bm_Bu_B=\nu_{k-1}t(E)$ by \eqref{eq:split}, so $u$
determines $t(E)$. Each point outside a proper flat $F$ belongs to just
one cover of $F$. Hence
\[
 p_Ft(F)=\sum_{G\gtrdot F}t(G)-t(E).
\]
Since $p_F>0$ for $\rk F<k$, we recover the point weights by
descending one rank at a time. Uniqueness also follows from
Kung's rank theorem for the point--hyperplane incidence matrix
\cite{Kung}, applied to the rank-$(k+1)$ truncation of the
simplification of $M$.
\end{proof}

\section{A reduction to the upper rank}\label{sec:reduction}

We prove Proposition~\ref{prop:inertia} by induction on $k$. The
point--line calculation proves both propositions for $k=1$.
For use in Section~\ref{sec:bounds}, we first carry out the reduction
for the full range $1\le k\le r-2$. We maximize in $u$ for fixed $x$.
Since $M/B$ has rank at least two, $d_B\ge2$. Put
\begin{equation}\label{eq:upper}
 y_B=\frac1{p_B}\sum_{C>B}x_C,\qquad
 S[x]=\sum_Bm_Bp_By_B^2-\sum_Ch_Cx_C^2 .
\end{equation}
Completing the square in \eqref{eq:form} gives
\begin{equation}\label{eq:complete}
 Q_k[u,x]=S[x]-\sum_Bm_Bp_B(u_B-y_B)^2,\qquad
 (Sx)_C=\sum_{B<C}m_By_B-h_Cx_C .
\end{equation}
The change of variables $(u,x)\mapsto(u-y,x)$ shows that $Q_k$ and
$S$ have the same number of positive eigenvalues. For point weights
of total zero, the formula for $y_B$ is the descent formula of
Section~\ref{sec:form}.

Now suppose $2\le k\le r-2$. Taking $x_C=b_C$
gives $y_B=b_B$ and $Sx=m$ by \eqref{eq:images}. Averaging over $e$
gives $S\theta=m$, where $\theta_C=(n-|C|)/n>0$. Choose the diagonal
matrix $D$ so that
\begin{equation}\label{eq:average}
 S\theta=D\theta=m,\qquad D=\diag(m_C/\theta_C)_C .
\end{equation}
Consider the equation $Sx=\lambda Dx$. Its eigenvalues are those of the
real symmetric matrix $D^{-1/2}SD^{-1/2}$, which is congruent to $S$.
Thus we need only show that $1$ is simple and all other eigenvalues are
nonpositive.

For $C\ne C'$ we have
\[
 S_{CC'}=\sum_{\substack{B<C\\B<C'}}\frac{m_B}{p_B}.
\]
Thus the graph of the positive off-diagonal entries joins flats sharing
a rank-$k$ flat. It is connected by basis exchange. Indeed, its vertices
are the closures in $M$ of the bases of the rank-$(k+1)$ truncation of
$M$. A single exchange either preserves the closure or gives two closures
sharing the flat spanned by the unchanged elements.

By \eqref{eq:average}, summing over unordered pairs of distinct flats gives
\begin{equation}\label{eq:laplace}
 x\tr(D-S)x
 =\sum_{\{C,C'\}} S_{CC'}\theta_C\theta_{C'}
       \left(\frac{x_C}{\theta_C}-\frac{x_{C'}}{\theta_{C'}}\right)^2 .
\end{equation}
By connectivity the sum in \eqref{eq:laplace} vanishes precisely on $\R\theta$. On an
eigenvector the left side is $(1-\lambda)x\tr Dx$. Thus $\lambda\le1$
and $1$ is simple.

To exclude $0<\lambda<1$ it suffices to prove $\lambda^2\ge\lambda$.
For an eigenvector $x$ this amounts to
\[
 0\le(\lambda^2-\lambda)x\tr Dx
    =(Sx)\tr D^{-1}(Sx)-S[x]
    =\sum_C\theta_C\frac{(Sx)_C^2}{m_C}-S[x] .
\]
Here the weight $m_C$ in the denominator allows us to use
\eqref{eq:delta} in $\res MC$. We introduce an auxiliary quadratic form for each $e\in E$.
Put $\rho=Sx$ and
\begin{equation}\label{eq:energy}
 \Ecal_e(x)=\sum_{C:\,e\notin C}\frac{\rho_C^2}{m_C}-S[x].
\end{equation}
Since $C$ avoids $e$ for a fraction $\theta_C$ of the choices of $e$,
the average of \eqref{eq:energy} is exactly the preceding expression.
In Section~\ref{sec:projection} we prove $\Ecal_e(x)\ge0$ for every $x$ and $e$.

For related spectral arguments see Chan and Pak
\cite[Theorem 3.4]{CP} and An's proof \cite{An} of the strong Mason
conjecture, given in \cite[\S 3.1]{Jin}. For the original proofs of the
latter see \cite{ALOV,BH}.

\section{Projection on intervals of rank two}\label{sec:projection}

Assume $2\le k\le r-2$ and fix $A$. The contraction $M/A$ is loopless of rank
$r-k+1\ge3$. The covers $B>A$ are its points, and the flats
$C>A$ of rank $k+1$ are its lines. Write $s_{AC}$ for the number of
points on the line $C$ in this contraction. For point weights on $M$
we have
\begin{equation}\label{eq:interval}
 t(C)=\sum_{A<B<C}t(B)-(s_{AC}-1)t(A).
\end{equation}
Every point in $C$ outside $A$ is counted once in the sum, and each
point in $A$ is counted $s_{AC}$ times. We shall interpret the error
in this formula as a projection error.

Let $N_A$ have rows indexed by $C>A$, columns indexed by $B>A$ and
entries $\one_{\{B<C\}}$. The matrix form of \eqref{eq:lines} in $M/A$ is
\begin{equation}\label{eq:gram}
 N_A\tr N_A=D_A+\one\one\tr,\qquad D_A=\diag(p_B)_{B>A}.
\end{equation}
The diagonal entries are $d_B$ and all other entries are one, as in
Ryser's proof of the de Bruijn--Erd\H{o}s theorem~\cite{Ryser}.

Restrict $x,y$ to the flats above $A$. By \eqref{eq:upper},
$N_A\tr x=D_Ay$. Comparing with \eqref{eq:gram}, we see that
$N_Ay$ would be the orthogonal projection of $x$ onto the column
space of $N_A$ if $\sum_{B>A}y_B=0$.

We can arrange this without changing the relation $N_A\tr x=D_Ay$.
Take $e\notin A$. Since $\sum_{C>B}b_C=p_Bb_B$, the relation is
preserved on subtracting the same multiple of $b$ on both ranks.
Exactly $p_A$ of the covers of $A$ avoid $e$. Thus we put
\begin{equation}\label{eq:z}
 z_A=\frac1{p_A}\sum_{B>A}y_B,\qquad
 X_C=x_C-z_Ab_C,\qquad Y_B=y_B-z_Ab_B .
\end{equation}
Now $\sum_{B>A}Y_B=0$, so
\[
 N_A\tr X=D_AY=(D_A+\one\one\tr)Y=N_A\tr N_AY.
\]
Thus $N_AY$ is the orthogonal projection of $X$ onto the column
space of $N_A$. Writing $r_A=X-N_AY$, we obtain by Pythagoras
\begin{equation}\label{eq:pyth}
 \norm{r_A}^2=\norm{X}^2-\norm{N_AY}^2
          =\sum_{C>A}X_C^2-\sum_{B>A}p_BY_B^2.
\end{equation}
If $e\in C\setminus A$, exactly one intermediate flat contains $e$.
If $e\notin C$, none does. Thus $\sum_{A<B<C}b_B=s_{AC}-1+b_C$,
and the residual is
\[
 r_{AC}=x_C-\sum_{A<B<C}y_B+(s_{AC}-1)z_A .
\]
This is precisely the error in \eqref{eq:interval}. In particular $r_A$
is independent of $e$.

For example, suppose $M/A$ is free on $1,2,3,4$ and $e=4$.
The three solid edges avoid $4$. All six rows enter the projection.
\begin{center}
\begin{minipage}[c]{.38\linewidth}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,
  every node/.style={font=\small},baseline=(current bounding box.center)]
 \coordinate (p1) at (0,2.15);
 \coordinate (p2) at (2.9,2.15);
 \coordinate (p3) at (2.9,0);
 \coordinate (p4) at (0,0);
 \draw[edgeblue,line width=1.15pt] (p1)--node[above]{$12$}(p2)
    --node[right]{$23$}(p3)--node[pos=.30,sloped,above]{$13$}(p1);
 \draw[edgeorange,dashed,line width=.95pt] (p1)--node[left]{$14$}(p4)
    --node[below]{$34$}(p3);
 \draw[edgeorange,dashed,line width=.95pt] (p4)--node[pos=.33,sloped,above]{$24$}(p2);
 \fill[edgeblue] (p1) circle (2pt) node[left]{$1$};
 \fill[edgeblue] (p2) circle (2pt) node[right]{$2$};
 \fill[edgeblue] (p3) circle (2pt) node[right]{$3$};
 \fill[edgeorange] (p4) circle (2pt) node[left]{$4$};
\end{tikzpicture}
\end{minipage}
\hspace{.04\linewidth}
\begin{minipage}[c]{.49\linewidth}
\centering
$\displaystyle
 N_A=
 \left(\begin{array}{cccc}
 1&1&0&0\\1&0&1&0\\0&1&1&0\\ \hline
 1&0&0&1\\0&1&0&1\\0&0&1&1
 \end{array}\right)
 \begin{array}{@{}l@{}}
 \color{edgeblue}12\\ \color{edgeblue}13\\ \color{edgeblue}23\\
 \color{edgeorange}14\\ \color{edgeorange}24\\ \color{edgeorange}34
 \end{array}$
\end{minipage}
\end{center}
Take $x_{12}=1$ and all other entries zero, using the labels in the
figure. Then $y=(1/2,1/2,0,0)$, $z_A=1/3$ and, in the indicated row order,
\[
 r_A=\tfrac16(2,-1,-1,-1,-1,2)\tr .
\]
At each vertex the three incident entries sum to zero. This is the
orthogonality $N_A\tr r_A=0$.

\pagebreak[3]
Now fix $C$. Since $\rk C=k+1$, we may apply \eqref{eq:delta}
to $\res MC$ at $k-1$, with denominator $\nu_k(\res MC)=m_C$.
Write $Q_C=Q_{\res MC,k-1}$ and put
$v_C=((z_A)_{A<C},(y_B)_{B<C})$, using the coordinates computed
in $M$. To obtain $\rho_C$ as the upper weighted sum, let $\alpha^C$
be the incidence vector of any point of $C$ on these two ranks.
By \eqref{eq:split} in $\res MC$,
\[
 \sum_{B<C}m_B\alpha^C_B=h_C,\qquad
 \sum_{B<C}m_B(y_B-x_C\alpha^C_B)=\rho_C .
\]
We therefore apply \eqref{eq:delta} to $v_C-x_C\alpha^C$ and put
\begin{equation}\label{eq:shift}
 \Delta_C:=\Delta_{\res MC,k-1}(v_C-x_C\alpha^C)
    =\frac{\rho_C^2}{m_C}-Q_C[v_C-x_C\alpha^C].
\end{equation}
By \eqref{eq:images}, two choices of $\alpha^C$ differ by an element
of $\ker Q_C$, so $\Delta_C$ is independent of the choice.

\begin{projectionlemma}
For every $e\in E$ and every $x$,
\begin{equation}\label{eq:decomposition}
 \Ecal_e(x)=\sum_{C:\,e\notin C}\Delta_C
           +\sum_{A:\,e\notin A}m_A\norm{r_A}^2 .
\end{equation}
\end{projectionlemma}

\begin{proof}
Substituting \eqref{eq:energy} and \eqref{eq:shift} cancels the terms
$\rho_C^2/m_C$. It remains to prove
\[
 S[x]+\sum_{A:\,e\notin A}m_A\norm{r_A}^2
 =\sum_{C:\,e\notin C} Q_C[v_C-x_C\alpha^C].
\]
By \eqref{eq:upper} and \eqref{eq:pyth} the left side is
\begin{align*}
 &\sum_Bm_Bp_By_B^2-\sum_Ch_Cx_C^2\\
 &\qquad+\sum_{A:\,e\notin A}m_A\left(\sum_{C>A}(x_C-b_Cz_A)^2
                     -\sum_{B>A}p_B(y_B-b_Bz_A)^2\right).
\end{align*}
The terms with $e\in C$ or $e\in B$ cancel between the two lines.
Indeed, \eqref{eq:split} in $\res MC$ and $\res MB$ gives
\[
 \sum_{A<C} b_A m_A=h_C\quad(e\in C),\qquad
 \sum_{A<B} b_A m_A=m_B\quad(e\in B).
\]
For $e\notin B$, the terms involving $y_B$ are
$p_B(m_By_B^2-\sum_{A<B}m_A(z_A-y_B)^2)$.
Assign one copy of the expression in parentheses to each of the
$p_B$ covers of $B$ avoiding $e$.
The contribution at such a $C$ is then
\[
 \sum_{A<C}m_A(z_A-x_C)^2+\sum_{B<C}m_By_B^2
   -\sum_{A<B<C}m_A(z_A-y_B)^2-h_Cx_C^2 .
\]
Expanding the square in $z_A-x_C$ and using \eqref{eq:incidence}
in $\res MC$, we get
\[
 Q_C[v_C]-2x_C\sum_{A<C}m_Az_A
      +x_C^2\Bigl(\sum_{A<C}m_A-h_C\Bigr).
\]
By \eqref{eq:images}, $Q_C\alpha^C=((m_A)_{A<C},0)$ and
$Q_C[\alpha^C]=\nu_{k-2}(\res MC)=\sum_{A<C}m_A-h_C$.
Thus the contribution at $C$ is $Q_C[v_C-x_C\alpha^C]$, as required.
\end{proof}

Each $\Delta_C$ is nonnegative by induction. Hence $\Ecal_e(x)\ge0$.
Averaging over $e$ gives $\lambda^2\ge\lambda$ for every eigenvalue in
Section~\ref{sec:reduction}. This proves Proposition~\ref{prop:inertia}.

The first sum in \eqref{eq:decomposition} is essential. For $M=\mathrm{AG}(3,2)$
and $k=2$, each $M/A$ is the Fano plane, so $N_A$ is square and
invertible by \eqref{eq:gram}. Thus every $r_A$ vanishes. Let $x$
be the indicator of one plane $C_0$. Since $m_B=1$, $p_B=2$ and
$m_C=h_C=3$, we have $2y_B=\one_{\{B<C_0\}}$.
By \eqref{eq:complete}, $\rho$ is zero on $C_0$ and the plane parallel to it,
and $1/2$ on each of the other twelve planes, which meet $C_0$ in a pair.
Thus $S[x]=0$. One plane in each of the six other parallel pairs
avoids $e$, so $\Ecal_e(x)=6(1/2)^2/3=1/2$.

\section{The kernel and the equality cases}\label{sec:kernel}

\begin{proof}[Proof of Proposition~\ref{prop:kernel}]
By \eqref{eq:images}, differences of point-incidence vectors lie in
$\ker Q_k$. We prove that they span it by induction on $k$, starting
with the point--line calculation in Section~\ref{sec:form}.

\pagebreak[3]
Let $k\ge2$ and $(u,x)\in\ker Q_k$. By \eqref{eq:blocks} and
\eqref{eq:complete}, $u=y$ and $\rho=Sx=0$. Thus
$\Ecal_e(x)=0$ for every $e$. Each $A$ and each $C$ avoids some $e$,
so \eqref{eq:decomposition} gives
\[
 \Delta_C=0\quad\text{for every }C,\qquad
 r_A=0\quad\text{for every }A.
\]
We use the first equalities to descend one rank and the second to
recover $x$.

Fix $C$. Apply \eqref{eq:reverse} in $\res MC$ with $a=\one-\alpha^C$
and $v=v_C-x_C\alpha^C$. We have equality since $\Delta_C=0$,
and $Q_C(v,a)=\rho_C=0$. Thus $v\in\ker Q_C$.
The upper block of $Q_Cv_C=x_CQ_C\alpha^C$ vanishes, giving for $B<C$
\[
 \sum_{A<B}m_Az_A=h_By_B.
\]
The interval $[\varnothing,B]$ is the same in $\res MC$ and $M$,
so both $m_A$ and $h_B$ are unchanged. As every $B$ has a cover,
these are all the upper equations for $(z,y)\in\ker Q_{M,k-1}$.
The lower equations are $p_Az_A=\sum_{B>A}y_B$, precisely
\eqref{eq:z}. Thus the descent takes place on $M$ itself.

By induction there are point weights of total zero such that
$z_A=t(A)$ and $y_B=t(B)$. For each $C$ take any $A<C$. Since
$r_{AC}=0$, \eqref{eq:interval} gives
\[
 x_C=\sum_{A<B<C}t(B)-(s_{AC}-1)t(A)=t(C).\qedhere
\]
\end{proof}

This completes the proof of Theorem~\ref{thm:main}. Let
$U=(\one_{\{P\le B\}})_{B,P}$. By uniqueness, $U$ has rank $s$, so
the point weights of total zero give a kernel of dimension $s-1$
for $Q_k$. The gap in \eqref{eq:main}, obtained by subtracting the
left side from the right, is a positive semidefinite quadratic form
with kernel $\operatorname{im}U$. Its rank is therefore $|\F_k|-s$.

Return to the six edges in the figure, now viewed as the rank-two
flats of the free matroid on $1,2,3,4$. Take $k=2$ and write
$\sigma_1,\sigma_2,\sigma_3$ for $u_{12}+u_{34}$, $u_{13}+u_{24}$,
$u_{14}+u_{23}$, respectively, and let $\bar\sigma$ be their mean.
The gap in \eqref{eq:main} is
\[
 \frac{(\sum_{i<j}u_{ij})^2}{3}
  +\sum_{i<j}u_{ij}^2-\frac12\sum_{i<j<l}(u_{ij}+u_{il}+u_{jl})^2
 =\frac12\sum_{a=1}^3(\sigma_a-\bar\sigma)^2 .
\]
Adjacent edges occur together in one triple and opposite edges in none.
Subtracting $(\sigma_a-\bar\sigma)/2$ from each edge in pair $a$ makes
the sums equal, giving point sums by Theorem~\ref{thm:main}. The
corrections sum to zero at each vertex, so they are orthogonal to all
point sums. Thus here the gap is the squared distance to that space.
For example, $u_{12}=1$ with all other weights zero gives a gap of
$1/3$. All $r_A$ in \eqref{eq:decomposition} vanish
for this matroid, since each $M/A$ is free of rank three and $N_A$
is an invertible $3\times3$ matrix.

\newpage
\section{A bound for the characteristic coefficients}\label{sec:bounds}

Unless otherwise stated, we assume $1\le k\le r-2$ in this section.
Taking $u_B=1$ in \eqref{eq:main} gives
$\nu_k^2/\nu_{k-1}-\nu_{k+1}\ge\sum_C m_C^2/h_C$ as in
\cite[Proposition 4.6]{DLM}. Taking $x_C=1$ in
\eqref{eq:upper} gives $y_B=d_B/p_B=1+1/p_B$. We vary the constant
term and apply \eqref{eq:main} to $u_B=1/p_B-\lambda$.

\begin{corollary}\label{cor:cover}
For $1\le k\le r-2$, put $H_k=\sum_B m_B/p_B$ and
$q_C=\sum_{B<C}m_B/p_B$. Then
\begin{equation}\label{eq:cover}
 \frac{\nu_k^2}{\nu_{k+1}}-\nu_{k-1}\ge H_k ,
\end{equation}
with equality if and only if $q_C/m_C$ is independent of $C$,
or equivalently if there are point weights with $t(C)=1$ for every $C$.
More precisely, let
\[
 R=\frac{\nu_k^2}{\nu_{k+1}}-\nu_{k-1}-H_k,\qquad
 \Phi(\lambda)=\sum_C\frac{(q_C-\lambda m_C)^2}{h_C}.
\]
We have
\begin{equation}\label{eq:remainder}
 \min_{\lambda\in\R}\Phi(\lambda)
 \le \frac{H_kR}{H_k+R}\le R .
\end{equation}
Equality in the first inequality holds if and only if the weights
\[
 u_B=\frac1{p_B}-\lambda_*,
 \qquad
 \lambda_*=\frac{\nu_k H_k}{\nu_k^2-\nu_{k-1}\nu_{k+1}}
\]
are point sums. Equality in the second holds if and only if $R=0$.
\end{corollary}

\begin{proof}
Write $a=\nu_{k-1}$, $b=\nu_k$, $c=\nu_{k+1}$ and $H=H_k$.
Setting $u=y$ in \eqref{eq:delta} and using \eqref{eq:complete}
shows that $T=mm\tr/c-S$ is positive semidefinite. Taking $x=\one$ in
\eqref{eq:complete} gives $S\one=m+q$, where $q=(q_C)_C$.
Since $\sum_Cq_C=\sum_B d_Bm_B/p_B=w_k+H$, we have
\[
 T\one=\frac bc\,m-q,\qquad
 \one\tr T\one=\frac bc\,w_{k+1}-w_k-H=R.
\]
This proves \eqref{eq:cover}, with equality precisely when
$T\one=0$. If $q=\lambda m$, summing over $C$ avoiding a fixed $e$
counts each $B$ avoiding $e$ exactly $p_B$ times. Thus
$\lambda c=b$ by \eqref{eq:split}, which proves the ratio criterion.

For \eqref{eq:remainder}, take $u_B=1/p_B-\lambda$ and translate
the upper coordinates by the same amount. Since this preserves the
differences in \eqref{eq:incidence},
\begin{align*}
 Q_k[u,x-\lambda\one]
  &=-H-2\lambda H+\lambda^2(w_k+w_{k+1})\\
  &\qquad+2\sum_C(q_C-\lambda m_C)x_C-\sum_Ch_Cx_C^2 .
\end{align*}
The maximum of the second line is $\Phi(\lambda)$. Comparing with
$(H-\lambda w_k)^2/a$ and using $w_k=a+b$, $w_{k+1}=b+c$, we get
\[
 \Phi(\lambda)\le g(\lambda):=H+\frac{(H-b\lambda)^2}{a}-c\lambda^2 .
\]
Equality here is exactly equality in \eqref{eq:main} for these weights.

Since $b^2-ac=c(H+R)>0$, the minimum of $g$ occurs at $\lambda_*$.
Consequently
\[
 0\le\min_\lambda\Phi(\lambda)\le\Phi(\lambda_*)\le g(\lambda_*)
   =H-\frac{cH^2}{b^2-ac}=\frac{HR}{H+R}.
\]
This proves \eqref{eq:remainder}. Equality in its first inequality requires
$\Phi(\lambda_*)=g(\lambda_*)$. Conversely, if
$\Phi(\lambda_*)=g(\lambda_*)$, then $g-\Phi$ is nonnegative and
vanishes at $\lambda_*$. Thus $\Phi'(\lambda_*)=g'(\lambda_*)=0$
and $\Phi$ also takes its minimum there. Theorem~\ref{thm:main} gives
the point-sum condition. The second inequality is strict for $R>0$.

It remains to prove the point-sum criterion for \eqref{eq:cover}.
If $R=0$, then $\lambda_*=\nu_k/\nu_{k+1}$ and $q_C=\lambda_*m_C$.
By equality in \eqref{eq:remainder} we can write
$1/p_B-\lambda_*=t(B)$. By \eqref{eq:split}
in $\res MC$,
\[
 h_Ct(C)=q_C-\lambda_*(m_C+h_C)=-\lambda_*h_C .
\]
Multiplying all point weights by $-1/\lambda_*$ gives the required
sums. Conversely, if $t(C)=1$ for
every $C$, then $p_Bt(B)=d_B-t(E)$ by the descent formula in Section~\ref{sec:form}.
Thus $t(B)=1-(t(E)-1)/p_B$. Summing against $m_B$ over $B<C$ gives
$m_C=(t(E)-1)q_C$. As $m_C,q_C>0$, we have $t(E)>1$ and
$q_C/m_C=1/(t(E)-1)$ for every $C$.
\end{proof}

Equality for $u_B=1$ holds precisely when there are point weights
with $t(B)=1$ for all $B$. For $k\ge2$ this is the equality
condition in \eqref{eq:cover} one rank lower.

Corollary~\ref{cor:cover} implies the normalized inequalities of
Dong, Liu and Mao \cite[Theorems 4.7 and 1.7]{DLM}.
\begin{corollary}\label{cor:normalized}
For $1\le k\le r-2$,
\begin{equation}\label{eq:normalized}
 \nu_k^2\ge\frac{(k+1)(n-k)}{k(n-k-1)}\nu_{k-1}\nu_{k+1}.
\end{equation}
For $1\le k\le r-1$,
\[
 w_k^2\ge\frac{(k+1)(n-k+1)}{k(n-k)}w_{k-1}w_{k+1}.
\]
In either inequality equality holds if and only if every circuit of
$M$ has at least $k+3$ elements.
\end{corollary}

\begin{proof}
Choose a basis $I_B$ of each $B$. Summing \eqref{eq:weisner} over
$e\in I_B$ gives
\[
 km_B=\sum_{A<B}m_A|I_B\setminus A|\ge\sum_{A<B}m_A .
\]

\pagebreak[3]
If $A<B$, each $C>B$ contains a second cover of $A$, namely
$\cl(A\cup\{f\})$ for any $f\in C\setminus B$. Distinct $C$ yield
distinct second covers, since two covers of $A$ determine their join.
Thus $d_B\le d_A-1$. The points of $M/A$ partition $E\setminus A$,
so $3\le r-k+1\le d_A\le n-|A|\le n-k+1$.
As $t/(t-2)$ decreases for $t>2$, we obtain
\begin{align*}
 kH_k&\ge\sum_A m_A\sum_{B>A}\frac1{d_B-1}
        \ge\sum_A m_A\frac{d_A}{d_A-2}\\
     &\ge\frac{n-k+1}{n-k-1}w_{k-1}
        \ge\frac n{n-k-1}\nu_{k-1}.
\end{align*}
For the final step, summing \eqref{eq:split} over $e$ gives
$n\nu_{k-1}=\sum_A m_A(n-|A|)$. Inserting this bound for $H_k$
in \eqref{eq:cover} proves \eqref{eq:normalized}.

Equality forces $d_A=n-k+1$ and $d_B=n-k$ throughout, since all
$m_A$ are positive and the decrease is strict. Since $d_B\le n-|B|$,
every $B$ has size $k$ and the $d_B$ points of $M/B$ are singletons. Thus every $C$
has size $k+1$. If $D$ were a circuit of size at most $k+2$, choose
$f\in D$ and extend $D\setminus\{f\}$ to an independent set of size
$k+1$. Its closure contains $f$ as well, a contradiction. Conversely,
in the absence of such circuits every set of size at most $k+1$ is an
independent flat. Then $w_j=\binom nj$ and $\nu_j=\binom{n-1}j$ for
$j\le k+1$, giving equality.

Finally, adjoining a coloop leaves the circuits unchanged and gives
$\chi_{M\oplus U_{1,1}}(t)=(t-1)\chi_M(t)$. The reduced coefficients
of $M\oplus U_{1,1}$ are the $w_j$ of $M$. Applying
\eqref{eq:normalized} with $n+1$ elements and rank $r+1$ proves the
assertion for $w_k$, including $k=r-1$.
\end{proof}

Brylawski's normalization uses the number $s=w_1$ of points.
Simplification preserves the lattice of flats, so both inequalities
in Corollary~\ref{cor:normalized} also hold with $s$ in place of $n$.
The circuit condition then applies to the simplification.

If $s<n$, a parallel pair is a two-element circuit, so both
inequalities with $n$ are strict. For instance, adjoining a
parallel copy of an element to a free matroid gives equality at every
index for $s$ and at none for $n$.

We illustrate the equality conditions. For the Fano plane at $k=1$,
$q_C/m_C=3/4$ on every line, so \eqref{eq:cover} is an equality.
The three-element circuits make \eqref{eq:normalized} strict.

At $k=1$ every choice of $1/p_B-\lambda$ is a point sum. Hence
the first inequality in \eqref{eq:remainder} is always an equality.
Consider the simple rank-three matroid on five points whose only
three-point line is $123$.
We have $(\nu_0,\nu_1,\nu_2)=(1,4,5)$, $p_1=p_2=p_3=2$ and
$p_4=p_5=3$. Each line has $h_C=1$.
\begin{center}
 \begin{minipage}[c]{.39\linewidth}
 \centering
 \begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
 \coordinate (p1) at (0,0);
 \coordinate (p2) at (1.65,0);
 \coordinate (p3) at (3.82,0);
 \coordinate (p4) at (.48,1.73);
 \coordinate (p5) at (3.08,1.38);
 \foreach \i in {1,2,3}{
  \draw[black!50!linkblue,thin] (p\i)--(p4) (p\i)--(p5);}
 \draw[black!50!linkblue,thin] (p4)--(p5);
 \draw[edgeblue,line width=1.35pt] (p1)--(p3);
 \foreach \i in {1,2,3}{\filldraw[fill=black,draw=white,line width=.4pt]
   (p\i) circle (2.15pt) node[below=1pt,text=black]{$\i$};}
 \foreach \i in {4,5}{\filldraw[fill=black,draw=white,line width=.4pt]
   (p\i) circle (2.15pt) node[above=1pt,text=black]{$\i$};}
 \end{tikzpicture}
 \end{minipage}
 \hspace{.025\linewidth}
 \begin{minipage}[c]{.55\linewidth}
 \centering
 \setlength{\tabcolsep}{5pt}
 \begin{tabular}{@{}lrrr@{}}
 Line $C$ & Count & $m_C$ & $q_C$\\ \midrule
 \textcolor{edgeblue}{$123$} & 1 & 2 & $3/2$\\
 $i4,\,i5\ (1\le i\le3)$ & 6 & 1 & $5/6$\\
 $45$ & 1 & 1 & $2/3$
 \end{tabular}
 \end{minipage}
\end{center}
Here $H_1=13/6$ and $R=16/5-1-13/6=1/30$. Both $g$ and $\Phi$ attain their minima at
$\lambda_*=26/33$. Thus
\[
 \min_\lambda \Phi(\lambda)
   =\frac{(-5)^2+6\cdot3^2+(-8)^2}{66^2}
   =\frac{13}{396}=\frac{65}{66}R .
\]
The factor $65/66$ is exactly $H_1/(H_1+R)$.

Both inequalities in \eqref{eq:remainder} can be strict. Take the
rank-four matroid on six elements whose bases are all four-element
sets except $1234$. At $k=2$ we have $p_B=2$ for pairs in $1234$ and
$p_B=3$ otherwise. Then $u_B=1/p_B-\lambda$ cannot be point sums,
since $u_{12}+u_{56}-u_{15}-u_{26}=1/6$. Here
$(\nu_1,\nu_2,\nu_3)=(5,10,9)$, $H_2=6$ and $R=1/9$.
The flat $1234$, the twelve triples meeting it in two elements and
the four meeting it in one contribute, respectively,
\[
 \Phi(\lambda)=3(1-\lambda)^2+6(7/6-\lambda)^2+2(1-\lambda)^2
           =11(\lambda-12/11)^2+5/66.
\]
Thus \eqref{eq:remainder} reads $5/66<6/55<1/9$.

Here $g$ and $\Phi$ both attain their minima at $12/11$. To see
that the minimizers can differ, take $U_{2,3}\oplus U_{3,3}$ at
$k=2$. Then $(\nu_1,\nu_2,\nu_3)=(5,9,7)$
and $H_2=13/2$. The rank-three flats meet the first summand in
zero, one or three elements, with respective counts $1,9,3$. Hence
\[
 \Phi(\lambda)=\tfrac12(1-\lambda)^2
       +\tfrac92(4/3-\lambda)^2+(5/2-2\lambda)^2 .
\]
Its minimum occurs at $23/18$, whereas $\lambda_*=117/92$.

\section*{Appendix. Comparison with the Chow ring}

For $1\le k\le r-2$ let $N$ be the rank-$(k+2)$ truncation of $M$.
Truncation preserves the flats of ranks at most $k+1$ and their
lower intervals. Hence $w_j(N)=w_j(M)$ and $\nu_j(N)=\nu_j(M)$
for $0\le j\le k+1$. Simplification preserves the lattice of flats
and hence the Chow ring with its classes $\alpha,\beta$.

Write $x_F$ for the class of a nonempty proper flat of $N$ in its
Chow ring. The vectors $\alpha$ and $b$ in \eqref{eq:images}, extended
by the same rule to all such flats, represent the classes $\alpha$
and $\beta$. Averaging over $e$ gives
$\beta=\sum_F\theta_F x_F$ with $\theta_F=(n-|F|)/n$.
For the pairing $(v,w)\mapsto\deg_N(\beta^{k-1}vw)$, the Gram matrix
on $\alpha,\beta$ is
$\bigl(\begin{smallmatrix}\nu_{k-1}&\nu_k\\ \nu_k&\nu_{k+1}\end{smallmatrix}\bigr)$
by \cite[Proposition 9.5]{AHK}. Its determinant is nonpositive by
\cite[Proposition 9.8]{AHK}. On the generators of ranks $k,k+1$ the
pairing has matrix $Q_k$ \cite[Proposition 3.9]{DLM}.
By \cite[Proposition 3.10]{DLM}, the form induced on $A^1(N)$ modulo
the kernel of multiplication by $\beta^{k-1}$ has exactly one positive
eigenvalue. Its pullback $Q_k$ therefore has at most one, and
\eqref{eq:images} supplies a positive direction.

\pagebreak[3]
Br\"and\'en and Leake \cite[Lemma 4.2, Theorems 4.3--4.4 and Example 7.19]{BL}
give another approach to log-concavity. The polynomial
$f(t)=\deg_N((\sum_Ft_Fx_F)^{k+1})/(k+1)!$ is Lorentzian on the
cone of strictly submodular parameters. The function
$F\mapsto1-|F|/n$ on nonempty subsets, extended by zero at
$\varnothing$, is submodular. Thus $\theta$ lies in the closure
of this cone. Writing $\partial_\theta$ for the directional
derivative, we see by approximation that the matrix
\[
 \Hess(\partial_\theta^{\,k-1} f)
    =\bigl(\deg_N(\beta^{k-1}x_Fx_G)\bigr)_{F,G}
\]
has at most one positive eigenvalue. The same holds for its principal
submatrix $Q_k$.

The class $\beta$ is nef \cite[Lemma 9.7]{AHK}. It is big because it
lies in the interior of the cone generated by the ray classes.
Indeed, these classes span $A^1(N)$ and all $\theta_F$ are positive.
For $k\ge2$, apply Hu and Xiao \cite[Theorem 6.12]{HX} to $k-1$ copies
of $\beta$ on the $(k+1)$-dimensional Bergman fan of $N$. The kernel
of multiplication by $\beta^{k-1}$ in degree one is spanned by the ray
classes it kills. For $\rk F<k$ the restriction of $\beta^{k-1}$
to $\res NF$ vanishes by dimension, so $\beta^{k-1}x_F=0$ by
\cite[(3.8)--(3.9)]{DLM}. Each class on the two remaining ranks pairs
nontrivially with a class on the other rank by \eqref{eq:form}. For $k=1$ the
multiplication is the identity. By Poincar\'e duality the pairing
$(v,w)\mapsto\deg_N(\beta^{k-1}vw)$ is nondegenerate on the quotient
of $A^1(N)$ by this kernel. The two remaining ranks generate the quotient, so the kernel of
$Q_k$ consists of their linear relations there. The degree-one
relations of $A^1(N)$ are generated by
$\sum_{F\ni e}x_F-\sum_{F\ni f}x_F$ for $e,f\in E$.
Setting all generators of rank less than $k$ to zero projects these
relations onto the two remaining ranks, giving precisely the span of
the differences of point-incidence vectors in Proposition~\ref{prop:kernel}.

\end{document}